\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[a4paper,textwidth=155mm,textheight=248mm,centering,headsep=7mm]{geometry}
\usepackage[unicode,colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue,
 pdfauthor={Shuaipu Cheng},pdftitle={Sharp canonical height discrepancies on the projective line and the cost of near equality}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\ar}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\allowdisplaybreaks[1]
\title[Extremal canonical height differences]{Sharp canonical height discrepancies on the projective line and the cost of near equality}
\author{Shuaipu Cheng}
\address{Wuhan University}
\email{2025202010032@whu.edu.cn}
\date{}
\begin{document}
\begin{abstract}
For a degree $d\ge2$ rational map on the projective line, the Sylvester matrix gives an upper bound for the naive height minus the canonical height with coefficient $(2d-1)/(d-1)$ on the logarithmic coefficient height. We prove this coefficient is best possible even for wandering rational points of maps over $\mathbb Q$. For an explicit family of coefficient height $\log t$ we calculate the supremum exactly and show that no rational point attains it. The least logarithmic height of a rational point coming within $\varepsilon$ of the supremum has order $\log t\cdot\log_d(\log t/\varepsilon)$, uniformly for $0<\varepsilon\le1$. In degree two we obtain the leading constant $2$. For each fixed map in the family we also determine the exact limiting cost per step as $\varepsilon$ tends to zero, using the resultant and the multiplier of the real fixed point. The proof combines simultaneous approximation to local fixed points with a converse estimate obtained from a factor of the fixed point equation.
\end{abstract}
\maketitle

\newcommand{\htcan}{\widehat h}
\newcommand{\Pone}{\mathbb P^1}
\newcommand{\PQ}{\mathbb P^1(\mathbb Q)}
\newcommand{\Qp}{\mathbb Q_p}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\gaph}{\mathcal E}
\newcommand{\nearht}{\mathcal H}
\newcommand{\vn}{\|\cdot\|_\infty}

\section{How much can the height fall?}
For $P=[A:B]\in\PQ$ in coprime integer coordinates, let
$h(P)=\log\max(|A|,|B|)$. A morphism $f=[F:G]$ of degree $d\ge2$
over $\mathbb Q$ is represented by integral binary forms of degree $d$
with no common projective zero. Choose their combined coefficient vector
primitive and write $h(f)$ for the logarithm of its maximum absolute entry.
All comparisons use these coordinates, without minimizing over changes of
variables. Put
\[
 \htcan_f(P)=\lim_{n\to\infty}d^{-n}h(f^n(P)),\qquad
 E_f(P)=h(P)-\htcan_f(P).
\]
The usual one-step comparison and a geometric sum give
\begin{equation}\label{h:standard}
 -\frac{h(f)+\log(d+1)}{d-1}
 \le E_f(P)\le
 \frac{(2d-1)h(f)+\log((2d)!)}{d-1}.
\end{equation}
The left-hand slope is immediate from $f(z)=tz^d$ at $P=1$, for
integers $t\ge2$. The right side presents an additional constraint.
Large cancellations in both coordinates must persist through many
successive iterates, simultaneously at the primes dividing a resultant.

For the rest of the paper fix $d\ge2$. Let $t$ run through the positive
multiples of
\[
 c_d=2(2d-1)\big(d^{2d-1}+(d-1)^{2d-1}\big),
\]
and consider
\begin{equation}\label{h:pencil}
 f_t=[F:G]=[tX^d-Y^d:tY^d-X^{d-1}Y].
\end{equation}
Write
\[
 Q=t^{2d-1}-1,\qquad S=Q/(t-1),\qquad R=tQ,\qquad
 M_t=\frac{\log(tS)}{d-1}.
\]
A point is wandering if its forward orbit is infinite.

\begin{theorem}\label{h:main}
For \eqref{h:pencil} one has
\[
 \sup_{P\in\PQ} E_{f_t}(P)
 =\sup_{\substack{P\in\PQ\\ P\ {\rm wandering}}} E_{f_t}(P)
 = M_t .
\]
No rational point attains the supremum. In particular the coefficient
$(2d-1)/(d-1)$ in \eqref{h:standard} cannot be decreased even if one
allows an arbitrary additive constant depending only on $d$ and restricts
to wandering points.
\end{theorem}

Indeed $h(f_t)=\log t$ and $M_t=(2d-1)\log t/(d-1)+O_d(1/t)$.
We also ask for the input height needed to see this discrepancy. For
$0<\varepsilon\le1$ put
\[
 \gaph_t(P)=M_t-E_{f_t}(P),\qquad
 \nearht_t(\varepsilon)=\min_{\substack{P\in\PQ\\
         \gaph_t(P)\le\varepsilon}} h(P),\qquad
 L=\log_d\!\left(\frac{\log t}{\varepsilon}\right).
\]
The minimum exists by Theorem~\ref{h:main} and finiteness at bounded
height. We use natural logarithms unless the base is displayed.

\begin{theorem}\label{h:cost}
Uniformly for $0<\varepsilon\le1$ as $t\to\infty$ along these multiples,
\begin{align*}
 \nearht_t(\varepsilon)&\ge
 2(\log t)L-O_d(\log t),\\
 \nearht_t(\varepsilon)&\le (2d-2)(\log t)L+O_d(\log t+L).
\end{align*}
In degree two,
\[
 \nearht_t(\varepsilon)=2(\log t)L+O(\log t+L).
\]
In particular, in degree two the ratio to $(\log t)L$ tends to $2$
uniformly in this range. The same assertions hold with the minimum
restricted to wandering points.
\end{theorem}

\subsection*{Context}
The fixed-parameter limit in Theorem~\ref{h:fixedth} has constant
$\tfrac12\log(R f_t'(1))$ per step. It uses the $p$-adic Subspace
Theorem and complements the uniform bounds above.

The construction of canonical heights is classical \cite{cs}.
Kawaguchi and Silverman \cite[Theorems 1 and 15]{ks} compare the
supremum of an absolute difference of canonical heights over algebraic
points with heights of morphisms. Taking the second map to be a power
map relates their distance to the naive height. We work with a signed
difference on rational points. Our question includes the height of a
point witnessing near equality.

The resultant estimate and the discounted sum of logarithmic gcds used
below are standard. See Wells \cite[Proposition 2.3 and Lemmas 2.4--2.7]{wells}
for the decomposition and the resultant bound in the computation of
canonical heights. The one-step inequalities underlying \eqref{h:standard}
also occur in \cite[Lemma 2, proof of (7)]{project}. Here we construct
a family in which all the finite-place upper bounds can be approached
simultaneously with the optimal real contribution. A quantitative
obstruction to this approximation comes from the degree $d-1$ factor
left after removing two rational fixed points.

\section{A sum of nonnegative losses}\label{h:losses}
For any primitive integral lift $\Phi=(F,G)$ as in the introduction,
put $R_\Phi=|\operatorname{Res}(F,G)|$. For primitive $V=(A,B)$
representing $P$, define
\[
 g(P)=\gcd(F(V),G(V))>0,\qquad
 a(P)=\frac{\|\Phi(V)\|_\infty}{\|V\|_\infty^d}.
\]
The latter function extends to $\Pone(\mathbb R)$.
The one-step difference is $d h(P)-h(f(P))=\log g(P)-\log a(P)$.

For clarity, the Sylvester map $(U,W)\mapsto UF+WG$ on a pair of
degree $d-1$ binary forms has determinant of absolute value $R_\Phi$.
Its adjugate expresses $R_\Phi X^{2d-1}$ and $R_\Phi Y^{2d-1}$ in this
image with integer coefficients bounded by
$(2d-1)!\exp((2d-1)h(f))$. Evaluating at $V$ shows that $g(P)$ divides
$R_\Phi$. Evaluating at a real vector of norm one gives
\[
 R_\Phi\le (2d)!\exp((2d-1)h(f))\,a(P).
\]
Also $a(P)\le(d+1)\exp(h(f))$. These bounds imply absolute convergence in
\begin{equation}\label{h:telescope}
 E_f(P)=\sum_{j=0}^{\infty}d^{-j-1}
 \big(\log g(f^jP)-\log a(f^jP)\big)
\end{equation}
by telescoping, proving existence of the limit and \eqref{h:standard}.
For a finite orbit the defining limit is zero.

For \eqref{h:pencil}, $R_\Phi=R$. For example, dehomogenize at $Y=1$
and use the roots of $t-x^{d-1}$. The homogeneous resultant in absolute
value is
\[
 t\left|\prod_{z^{d-1}=t}(tz^d-1)\right|
 =t\left|\prod_{z^{d-1}=t}(t^2z-1)\right|=tQ ,
\]
where the first factor $t$ accounts for $Y$ in $G$.
On the real unit sphere for the maximum norm,
\[
 t-1\le a(P)\le t+1.
\]
The lower bound uses the first coordinate when $|X|=1$ and the
second when $|Y|=1$. Equality on the left requires $|X|=|Y|=1$
and then $(X/Y)^d=(X/Y)^{d-1}=1$. Thus equality occurs precisely
at $[1:1]$, which is fixed.

With $P_j=f_t^jP$, \eqref{h:telescope} becomes the identity
\begin{equation}\label{h:gap}
 \gaph_t(P)=\sum_{j\ge0}d^{-j-1}
 \left(\log\frac R{g(P_j)}+\log\frac{a(P_j)}{t-1}\right).
\end{equation}
Both summands are nonnegative. Equality to zero would force $P=[1:1]$,
which has $E_{f_t}(P)=0<M_t$. This proves the strict upper bound in
Theorem~\ref{h:main}.

\section{Local fixed points and the duration of cancellation}\label{h:local}
Write $v_p(p)=1$ and $v_p(0)=+\infty$. At a prime $p\mid R$, put
$e=v_p(R)$. To compute $v_p(g(P))$ one can use any integral local
representative of $P$ with a unit coordinate, since changing such a
representative multiplies the two values by a common unit. We say
that the step has full cancellation at $p$ if $v_p(g(P))=e$.

At $p\mid t$, use $y=Y/X$ around infinity. When $v_p(y)\ge e$,
the values $t-y^d$ and $ty^d-y$ have valuations $e$ and $v_p(y)$.
It follows that $v_p(y)\ge ne$ guarantees full cancellation for the
first $n$ steps, with $y=0$ allowed.

At $p\mid Q$ the common zero modulo $p$ is finite and unique. In the
affine chart put
\[
 F_0(x)=tx^d-1,\quad G_0(x)=t-x^{d-1},\quad
 H(x)=F_0(x)-xG_0(x)=(t+1)x^d-tx-1.
\]
Indeed $F_0(x)+txG_0(x)=t^2x-1$, and at $u=t^{-2}\in\Zp$ both
values vanish modulo $p^e$. We have
\[
 H'(u)\equiv t(dt+d-1)\not\equiv0\pmod p.
\]
Otherwise $dt\equiv-(d-1)$, and raising to the power $2d-1$
would force $p\mid d^{2d-1}+(d-1)^{2d-1}$, contrary to
$p\mid Q$ and the choice of $t$. Hensel's lemma gives a unique root
$\alpha_p$ of $H$ in $u+p\Zp$, with $\alpha_p\equiv u\bmod p^e$.
At this point $v_p(G_0(\alpha_p))=e$. In fact both values are
divisible by $p^e$, and divisibility by $p^{e+1}$ of both would force
$\alpha_p\equiv u\bmod p^{e+1}$ by the linear identity, whereas
$G_0(u)=Q/t^{2d-2}$.

\begin{lemma}\label{h:duration}
Let $p\mid Q$ and $x\in u+p\Zp$. Put $s=v_p(x-\alpha_p)$.
The current cancellation has order $\min(s,e)$. If $s>e$, the new
point remains in this disk with distance valuation $s-e$. If $s\le e$,
the new point leaves the disk. In particular $s\ge ne$ suffices for
$n$ steps of full cancellation.
\end{lemma}
\begin{proof}
The polynomial $F_0-\alpha_pG_0$ has a simple root at $\alpha_p$
modulo $p$, since its derivative there equals
$H'(\alpha_p)+G_0(\alpha_p)$. Hence
\[
 v_p(F_0(x)-\alpha_pG_0(x))=s,\qquad
 G_0(x)\equiv G_0(\alpha_p)\pmod {p^s}
\]
for finite $s$. The smaller valuation of the two original coordinates
is therefore $\min(s,e)$. When $s>e$, division by $G_0(x)$ gives the
claimed distance. When $s\le e$, dividing both coordinates by $p^s$
leaves the first minus $\alpha_p$ times the second a unit, so the
reduced point differs from $[u:1]$. The point $\alpha_p$ itself is fixed.
\end{proof}

This local calculation also identifies a cost of near equality.
Let
\[
 D(X,Y)=Y^{d-1}+(t+1)\sum_{j=1}^{d-1}X^jY^{d-1-j}.
\]
Then $YF-XG=Y(X-Y)D(X,Y)$. For $p\mid S$, one has $p\nmid t-1$
since $S\equiv2d-1\bmod(t-1)$ and $2d-1\mid t$. Also $p\nmid t+1$
since $2d-1$ is odd and $t$ is even. In particular $u\not\equiv1\bmod p$.

\begin{proposition}\label{h:converse}
For $P=[A:B]\in\PQ$ with $D(A,B)\ne0$, one has
\[
 \gaph_t(P)\ge\frac{\log S}{d^2}\,
 d^{-((d-1)h(P)+\log(d(t+1)))/\log S}.
\]
\end{proposition}
\begin{proof}
For $p\mid S$ we have $e=v_p(S)$. Set $s_p=0$ if $P$ does not
reduce to $[u:1]$. Otherwise put $s_p=v_p(A/B-\alpha_p)$.
Since $B$ and $A/B-1$ are then units and $H$ has a simple root, we have
$s_p=v_p(D(A,B))$ in the latter case. Thus
\[
 \sum_{p\mid S}s_p\log p\le \log|D(A,B)|
 \le (d-1)h(P)+\log(d(t+1)).
\]
All $s_p$ are finite. Outside the disk there is no cancellation.
By Lemma~\ref{h:duration}, some step of index at most
$\lceil s_p/e\rceil$ has zero cancellation at $p$, with the first step
indexed by zero. Its contribution from $p$ to \eqref{h:gap} is at least
$e\log p\cdot d^{-2-s_p/e}$. Summing these losses and applying Jensen's
inequality to $z\mapsto d^{-z}$ with weights $e\log p/\log S$ gives
the result.
\end{proof}

If $D(A,B)=0$, the point is fixed and the rational root test on
$D(x,1)$ gives $h(P)\le\log(t+1)$. Such a point is outside
$\gaph_t(P)\le1$ for all sufficiently large $t$. Proposition~\ref{h:converse}
therefore implies, for every point in this range with $\gaph_t(P)\le\varepsilon$,
\begin{equation}\label{h:lower}
 h(P)\ge\frac{\log S}{d-1}
 \left(\log_d\frac{\log S}{\varepsilon}-2\right)
 -\frac{\log(d(t+1))}{d-1}.
\end{equation}
Since $\log S\ge(2d-2)\log t$, this proves the lower bound in
Theorem~\ref{h:cost}, uniformly down to arbitrarily small $\varepsilon$.

\section{Simultaneous approximation}\label{h:upper}
We first give a real estimate, ensuring control even for tolerances
much smaller than $1/t$. Put $C=8d^2$. For a primitive vector $V$
representing $P$, suppose that
\begin{equation}\label{h:real}
 \left\|\frac{V}{\|V\|_\infty}-(1,1)\right\|_\infty\le C^{-n},
 \qquad n\ge1.
\end{equation}
On the real maximum-norm unit sphere, $\Phi=(F,G)$ is
$d(t+1)$-Lipschitz by telescoping each monomial. The normalized map
$V\mapsto\Phi(V)/\|\Phi(V)\|_\infty$ is thus $4d$-Lipschitz, since
normalization costs at most $2/(t-1)$ and $t\ge3$. It fixes $(1,1)$.
Also $\log\|\Phi(V)\|_\infty$ is $2d$-Lipschitz there.
For $0\le j<n$ we obtain
\[
 0\le\log\frac{a(P_j)}{t-1}\le 2d(4d)^j C^{-n}\ll_d d^{-n}.
\]
If the first $n$ steps have full cancellation at all $p\mid R$, the
remaining terms of \eqref{h:gap} are bounded using $a(P_j)\le t+1$ and
$g(P_j)\ge1$. Consequently
\begin{equation}\label{h:good}
 \gaph_t(P)\ll_d d^{-n}\log t .
\end{equation}

To realize these conditions, choose an integer $z$ satisfying
$z\equiv\alpha_p\bmod p^{ne}$ at every $p\mid Q$ by the Chinese
remainder theorem. Take $1\le w\le R^n$ satisfying
\[
 w\equiv1\pmod {t^n},\qquad
 w\equiv (z-1)t^n\pmod {Q^n}.
\]
Set
\[
 B=t^n(1+C^n Q^n w),\qquad A=B+w.
\]
Then $\gcd(A,B)=\gcd(w,B)=1$. At the primes of $t$ we have
$v_p(B/A)\ge ne$. At those of $Q$, $B$ is a unit and
$A/B\equiv z\bmod p^{ne}$. These give the required cancellations.
Moreover $w/A\le C^{-n}$, giving \eqref{h:real}. The height satisfies
\[
 n\log R\le h([A:B])\le 2n\log R+n\log C+\log3.
\]
As $\log R>M_t$, these points have positive canonical height and are
wandering. Letting $n\to\infty$ proves Theorem~\ref{h:main}.

\section{The uniform upper bound}\label{h:uniform}
We turn the local conditions into a two-dimensional lattice problem.
For $n\ge1$ let $\Lambda_n$ consist of the integer pairs $(A,B)$ with
\begin{equation}\label{h:lat}
 t^n\mid B,\qquad
 A-\alpha_p B\in p^{n v_p(Q)}\Zp\quad(p\mid Q).
\end{equation}
The index is $R^n$ by the Chinese remainder theorem. For a real
number $b>1$ set
\[
 T_{n,b}(A,B)=(B,b^n(A-B)),\qquad L_{n,b}=T_{n,b}\Lambda_n.
\]
This lattice has determinant $(Rb)^n$. A lower bound on its shortest
vector will give the upper bound on the height we need.

\begin{lemma}\label{h:basis}
Let $\ell$ be the Euclidean length of a shortest nonzero vector of
$L_{n,b}$. Then $\ell\ll (Rb)^{n/2}$, and there is a pair in $\Lambda_n$
primitive at every prime of $R$ with
\[
 B>0,\quad |A/B-1|\le b^{-n},\qquad
 \max(|A|,|B|)\ll R(Rb)^n/\ell .
\]
The implied constants are absolute.
\end{lemma}
\begin{proof}
Extend a shortest vector $v$ to a basis $v,w$, possible by primitivity
in the lattice. Subtract a multiple of $v$ from $w$ so its parallel
component has length at most $\ell/2$. Its perpendicular component has
length $(Rb)^n/\ell$. Since $|w|\ge\ell$, this proves the first bound
and gives $|w|\ll(Rb)^n/\ell$.

Put $r=\prod_{p\mid R}p$. Choose a coset of $r\Lambda_n$ in
$\Lambda_n$ with $A$ a unit at primes of $t$ and $B$ a unit at primes
of $Q$. Such a pair exists by taking $B=t^n$ and imposing
$A\equiv1\bmod t$ together with \eqref{h:lat}. All pairs in its coset
have the same reductions at these primes. By rounding coefficients
in the basis $rv,rw$, every point in the plane is within distance
$J=r(|v|+|w|)$ of the transformed coset. Apply this at $(3J,0)$.
We get $2J\le B\le4J$ and $b^n|A-B|\le J$, as required.
\end{proof}

\begin{proposition}\label{h:min}
Every nonzero vector of $L_{n,C}$ has length $\gg_d t^{2n-1}$.
\end{proposition}
\begin{proof}
If $(A,B)\in\Lambda_n$, then $S^n\mid D(A,B)$. Indeed, for
$p\mid S$ we have $D(\alpha_p,1)=0$ and can substitute
$A\equiv\alpha_p B\bmod p^{nv_p(S)}$ even when $B$ is a nonunit.
For $D(A,B)\ne0$ this gives
\[
 S^n\le d(t+1)\max(|A|,|B|)^{d-1}.
\]
Use $S\ge t^{2d-2}$ and $\max(|A|,|B|)\le2\|T_{n,C}(A,B)\|_\infty$.

For $d\ge3$ there is no rational zero of $D(x,1)$. Its coefficients
are positive, so a rational root would be $-1/k$ with $k\ge1$
dividing $t+1$. Substitution into $H$ gives $k^{d-1}|k-t|=t+1$.
This fails for $k=1$ and $k=t+1$, and for $2\le k\le(t+1)/2$ the
left side is at least $2(t-1)>t+1$. Also $D(1,0)\ne0$.

In degree two a zero requires $B=-(t+1)A$. At every prime of $t-1$
the target $\alpha_p$ is $1$ by uniqueness. Hence
$(t-1)^n\mid A-B=(t+2)A$, and $t^n\mid A$ by \eqref{h:lat}.
Since $3\mid t$, we have $\gcd(t-1,t+2)=1$. Thus
$C^n|A-B|\ge (Ct(t-1))^n\ge t^{2n}$.
\end{proof}

Apply Lemma~\ref{h:basis} with $b=C$. Reducing the pair to primitive
coordinates preserves the conditions at primes of $R$. It satisfies
\eqref{h:real}, so the gap is $O_d(d^{-n}\log t)$. The height is at most
\[
 \log R+n\log(RC)-(2n-1)\log t+O_d(1)
 \le (2d-2)n\log t+O_d(\log t+n).
\]
Choose $n=\lceil L\rceil+O_d(1)$ with the additive constant sufficiently
large. The gap is at most $\varepsilon$ and the height exceeds $M_t$
for all sufficiently large $t$ by \eqref{h:lower}. This gives a
wandering point and completes the proof of Theorem~\ref{h:cost}.

\section{The limiting cost for a fixed map}\label{h:fixed}
We now fix both $d$ and $t$. Constants in this section may depend on
them. The multiplier of the real fixed point $1$ is
\[
 \lambda=f_t'(1)=\frac{dt+d-1}{t-1}>d.
\]
Unlike the preceding estimates, the following asymptotic uses the
Subspace Theorem and has no asserted uniformity in $t$.

\begin{theorem}\label{h:fixedth}
For each allowed $d,t$ we have
\[
 \lim_{\varepsilon\downarrow0}
 \frac{\nearht_t(\varepsilon)}{\log_d(1/\varepsilon)}
 =\tfrac12\log(R\lambda).
\]
The limit is unchanged if only wandering points are allowed.
\end{theorem}

Use the lattices \eqref{h:lat} with the real scaling $b=\lambda$
and write $T_n=T_{n,\lambda}$ and $\Delta=R\lambda$.
The following comparison explains why $\lambda$ is the right scale.

\begin{lemma}\label{h:durationreal}
Suppose $\gaph_t(P)\le d^{-m}$ for a sufficiently large integer $m$.
For $n=m-O(1)$, with a sufficiently large fixed loss of steps,
a primitive representative lies in $\Lambda_n$ and
$|A/B-1|\ll\lambda^{-n}$.
Conversely, if a pair in $\Lambda_n$ is primitive at each prime of
$R$ and $|A/B-1|\le\lambda^{-n}$, then $\gaph_t([A:B])\ll d^{-n}$.
\end{lemma}

\begin{proof}
Each failure of full cancellation in step $j$ costs at least
$d^{-j-1}\log 2$ in \eqref{h:gap}. Thus the first $m-O(1)$ steps
have full cancellation. At $p\mid Q$ this forces the congruence in
\eqref{h:lat} by Lemma~\ref{h:duration}. At $p\mid t$ full cancellation
requires reduction to infinity, and in its chart it requires
$v_p(y)\ge e$ since $ty^d-y$ has valuation $v_p(y)$ for $v_p(y)>0$.
The valuation falls by $e$ each step unless $y=0$. This proves the
necessary divisibility, and the same local calculations give
sufficiency for the first $n$ finite-place terms.

For the real part, take a small closed interval $I$ about $1$ on
which $f_t$ is regular with derivative bounded below by a constant
$\rho>1$. While $x_i=f_t^i(x)$ belongs to $I$ for $0\le i<j$, one has
\begin{equation}\label{h:distort}
 |x_j-1|\asymp\lambda^j |x-1|.
\end{equation}
Indeed, the successive ratios are $\lambda(1+O(|x_i-1|))$ for
$x\ne1$. Their relative errors are summable with bounded sum since
$|x_i-1|$ grows at least geometrically while the orbit is in $I$.
Shrink $I$ so the relative errors are less than $1/2$ in absolute
value. The estimate includes the first exit step.
By compactness the real loss $\log(a/(t-1))$ has a positive minimum
outside the interior of $I$. Thus $\gaph_t(P)\le d^{-m}$ forces the
orbit to stay in $I$ for $m-O(1)$ steps, and \eqref{h:distort}
gives the claimed initial distance.

Conversely $|x-1|\le\lambda^{-n}$ delays the first exit until at least
$n-O(1)$ by \eqref{h:distort}. Until then the real loss in step $j$
is $O(\lambda^{j-n})$ by local Lipschitz continuity. Its discounted
sum up to step $n-1$ or the first exit, whichever comes first, is
$O(d^{-n})$ since $\lambda>d$. The bounded losses thereafter also
contribute $O(d^{-n})$.
\end{proof}

\begin{lemma}\label{h:shape}
The shortest nonzero vector of $T_n\Lambda_n$ has Euclidean length
$\Delta^{n/2}\exp(o(n))$. This lattice has a basis of two vectors
with the same length estimate.
\end{lemma}

\begin{proof}
We use the $p$-adic Subspace Theorem of Schlickewei in the form
of \cite[Theorem 2.3]{bilu}. For $(A,B)\in\Lambda_n$ put
$U=\|T_n(A,B)\|_\infty$. Take the two linear forms
$B,A-B$ at infinity, $B,A$ at each $p\mid t$, and
$A-\alpha_pB,B$ at each $p\mid Q$. Take the algebraic roots corresponding to $\alpha_p$ under fixed
extensions of the $p$-adic absolute values. At each place the forms
are linearly independent with algebraic coefficients. The product of
their absolute values over these places, normalized by $|p|_p=1/p$,
is at most
\[
 U^2\lambda^{-n}R^{-n}=U^2\Delta^{-n}.
\]
If $0<U\le\Delta^{n/2}\exp(-\eta n)$ for a fixed $\eta>0$, this is
at most $\|(A,B)\|_\infty^{-\delta}$ for some fixed $\delta>0$ and all
large $n$, since $\|(A,B)\|_\infty\le2U$. All such pairs therefore lie
on finitely many rational lines.

Fix one such line with primitive direction $(a,b)$. For a multiple
$k(a,b)$, every finite condition in \eqref{h:lat} whose linear form
does not vanish on $(a,b)$ forces
$v_p(k)\ge n v_p(R)-O_{a,b}(1)$. Also the real norm gains a factor
$\lambda^n$ unless $a=b$. At primes dividing $t-1$ the local target
is $1$. At primes dividing $S$ it is a root of $D(x,1)$.

By the proof of Proposition~\ref{h:min}, the last polynomial has
no rational root for $d\ge3$, and its root for $d=2$ is $-1/(t+1)$.
Thus, with a constant depending on the line, $U$ is bounded below by
the $n$th power of the corresponding entry in the following list,
times that constant.
\[
\begin{array}{c|cccc}
 [a:b]&[1:0]&[1:1]&[-1:t+1]\ (d=2)&\text{all others}\\ \hline
 \text{base}& Q\lambda&tS&t(t-1)\lambda&R\lambda .
\end{array}
\]
Each entry exceeds $\sqrt\Delta$. In fact $Q\lambda>t$,
$tS>(t-1)\lambda$ since $t>2d$ and $S\ge t^2$, and in degree two
$t(t-1)\lambda=t(2t+1)>S$. This excludes all the exceptional
lines for large $n$.

Lemma~\ref{h:basis} gives the matching upper bound on the shortest
length. The reduced basis in its proof has the asserted lengths.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{h:fixedth}]
Take $m=\lfloor\log_d(1/\varepsilon)\rfloor$. By
Lemma~\ref{h:durationreal} a point of gap at most $\varepsilon$
has $\|T_n(A,B)\|_\infty\ll\exp h(P)$ for $n=m-O(1)$, so
Lemma~\ref{h:shape} gives $h(P)\ge\tfrac12 m\log\Delta-o(m)$.

For the reverse bound use Lemma~\ref{h:basis} with $b=\lambda$.
Lemma~\ref{h:shape} shows that the height is at most
$\tfrac12 n\log\Delta+o(n)$. By Lemma~\ref{h:durationreal},
$n=m+O(1)$ with a sufficiently large additive constant gives gap at
most $\varepsilon$. The lower bound forces $h(P)>M_t$ eventually,
whence these points are wandering.
\end{proof}
\subsection*{Scope}
The coefficient in \eqref{h:standard} is sharp over all degree $d$
maps with the stated coordinate convention. The cost estimates concern
only the family \eqref{h:pencil}. The factor $D$ bounds the length of short vectors in the same
lattice that produces the approximants. Its degree determines the
gap between the two uniform bounds. In higher degrees the fixed-map formula does not give a leading
constant uniform in the joint range $t\to\infty$, $0<\varepsilon\le1$.

\subsection*{Formalization background}
The starting point was the public Goldbach Proofs work \cite{lean}.
The lower Sylvester estimate in the file contributed by \texttt{csp233}
is explicitly adapted from \texttt{team109}. A separate upper-bound
file was contributed by \texttt{zzahyd}. The \texttt{csp233} file
combines one-step bounds over number fields with a proof of convergence,
the functional equation and a uniform comparison with coefficient
$(2d+\log((2d)!))/(d-1)$ multiplying $1+h(f)$.
It formalizes an existing comparison from \cite{project}.

\subsection*{AI assistance}
OpenAI Codex (GPT-6) generated the principal arguments and most of the text. It was also used to search the literature, check the proofs in a separate pass and prepare the manuscript. The new results here have not been formally verified in Lean.

\end{document}